\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={A four-cell test for replicator attraction in low-rank bimatrix games},pdfauthor={Ruixue Yuan and Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cont}{cont}
\DeclareMathOperator*{\argmax}{arg\,max}
\DeclareMathOperator{\conv}{conv}
\newcommand{\R}{\mathbb R}
\title{A four-cell test for replicator attraction\\ in low-rank bimatrix games}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.35em}
\begin{abstract}
For a sink of the preference graph of an~$m\times n$ bimatrix game, consider the mixed profiles that assign probability one to the sink. Suppose that each payoff matrix has rank at most one after row and column effects are removed. We prove that this set fails to attract a neighborhood uniformly under the replicator flow exactly when, at some cell of the sink, each player has a weakly improving switch, at least one switch is strict, and making both switches leads outside the sink. Given the sink, the test takes~$O(mn\min\{m,n\})$ payoff comparisons.

We prove attraction in the absence of this obstruction by projecting cumulative payoffs onto the plane and using signed area to exclude cycles. With one rank bound the test still decides whether a local source exists. Two rational~$3\times5$ games with the same strict preferences show its limit. In one the mass outside the sink decays uniformly at an exponential rate near the set. In the other the set is Lyapunov unstable.
\end{abstract}
\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\small\setlength{\baselineskip}{12.2pt}
\tableofcontents
\endgroup

\section{Introduction}
Can one tell from the rankings in a payoff table whether the replicator flow attracts nearby play to a given union of faces? For a sink of the preference graph, each unilateral improvement stays in the sink. Yet two weak improvements from one cell can lead outside the sink if made simultaneously. We give a rank condition under which this four-cell obstruction accounts for every failure of attraction.

In general, magnitudes matter. In a strict four-by-four family the preference graph stays fixed as attraction gives way to instability at a heteroclinic threshold, even though the sink has no local source~\cite[Theorem~1.1]{YuanSunThreshold}. Weighted payoff inequalities yield quantitative certificates of attraction in bimatrix games~\cite[Theorem~3.2]{YuanSunCertificates}. A different approach characterizes minimal attractors through isolation of sink chain components~\cite[Theorem~2.3 and Corollary~2.4]{YuanSunMergers}. For two-row games with ties and for strict three-by-three games, absence of a local source decides attraction, but in the latter class the answer can depend on magnitudes~\cite[Theorems~2.1, 4.1 and Example~6.2]{YuanSunSmall}.

The union of faces spanned by a sink is called its content. Biggar and Shames~\cite[Theorem~5.2]{BS} proved that the content lies in one chain component. Biggar and Papadimitriou~\cite{BP} introduced the local source obstruction and a sufficient payoff condition for attraction. Abbadi, Laraki and Mertikopoulos~\cite{ALM} study the relation between preference graphs and stability for a broader class of learning dynamics.

Our rank condition lets each player compare all actions using a single scalar signal from the opponent. Theorem~\ref{bim:main} extends the ordinal attraction test for two rows to games of arbitrary size. The proof has two parts. One scalar signal suffices to reduce mixed local sources to four cells in Section~\ref{sources}. With both signals, Section~\ref{bim:sec} rules out every exterior backward orbit that could stay near the content. Section~\ref{extensions} gives two extensions. Theorem~\ref{one:strict} shows why the reduction of local sources alone cannot decide attraction.

\subsection{The game and the four-cell test}

Consider an~$m\times n$ game with payoff matrices~$A,B$ for the row and column players. Write~$\Delta(I)$ for the probability simplex on~$I$ and~$\Delta_m=\Delta(\{1,\ldots,m\})$. The replicator flow~$\varphi_t$ on~$X=\Delta_m\times\Delta_n$ solves
\begin{equation*}
 \dot x_i=x_i\big((Ay)_i-x^{\mathsf T}Ay\big)\,,\qquad
 \dot y_j=y_j\big((x^{\mathsf T}B)_j-x^{\mathsf T}By\big)\,.
\end{equation*}
Supports are constant at all finite times, positive and negative. We identify a pure profile with its cell in the payoff table. The \emph{preference graph} has an arc for each unilateral switch that weakly increases the switching player's payoff. Ties give arcs in both directions.

Fix a \emph{sink equilibrium}~$H$, a strongly connected component with no outgoing arc. Call the cells in~$E=H^c$ forbidden. The probability of a forbidden cell under independent mixing and the \emph{content} of~$H$ are
\begin{equation*}
 Z(x,y)=\sum_{(i,j)\in E}x_i y_j\,,\qquad
 K=\cont(H)=\{(x,y):\supp x\times\supp y\subseteq H\}=Z^{-1}(0)\,.
\end{equation*}
Thus~$K$ is a union of closed product faces. It need not be convex.

A nonempty compact invariant set~$D$ is \emph{attracting} if it has a neighborhood~$U$ in~$X$ such that
\begin{equation*}
 \lim_{t\to\infty}\sup_{z\in U}\dist(\varphi_t z,D)=0\,.
\end{equation*}
We call~$D$ a \emph{minimal attractor} if it is attracting and contains no proper attracting subset. We allow~$D=X$. Uniform attraction implies Lyapunov stability by continuity on bounded time intervals. Conversely, stability and pointwise attraction on a neighborhood imply uniform attraction on a smaller compact neighborhood by a finite covering argument.

A rectangle~$I\times J$ \emph{crosses}~$H$ if it contains a forbidden cell. A \emph{local source} for~$H$ is a point of~$K$ that is a quasi-strict Nash equilibrium of~$(-A,-B)$ on the face of some crossing rectangle~\cite[Definition~2.1]{BP}. In the original game, each player's actions in use have equal payoff and each unused action in the rectangle pays strictly more. The equalities alone characterize the stationary points of the flow. We denote their set by~$\mathcal S$.

For a matrix~$M$ define its double differences by
\begin{equation*}
 (\Delta M)_{ij}=M_{ij}-M_{i1}-M_{1j}+M_{11}\,.
\end{equation*}
The rank of~$\Delta M$ is the rank of the bilinear form~$x^{\mathsf T}My$ restricted to the two zero-sum subspaces, as one sees by using differences of coordinate vectors as bases. It is independent of the reference row and column.

\begin{theorem}\label{bim:main}
Suppose~$\operatorname{rank}\Delta A\le1$ and~$\operatorname{rank}\Delta B\le1$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The content~$K$ is a minimal attractor.
\item There is no local source for~$H$.
\item No two rows~$i,k$ and two columns~$j,\ell$ satisfy
\begin{equation*}\tag{B1}\label{B1}
 \begin{gathered}
 (k,\ell)\in H\,,\qquad (i,j)\notin H\,,\\
 A_{i\ell}\ge A_{k\ell}\,,\qquad B_{kj}\ge B_{k\ell}\,,
 \qquad\text{with at least one strict inequality.}
 \end{gathered}
\end{equation*}
\end{enumerate}
Given~$H$, the test takes~$O(mn\min\{m,n\})$ pure payoff comparisons. Arbitrary ties are allowed.
\end{theorem}

By closure under weak improvements, both~$(i,\ell)$ and~$(k,j)$ in~\eqref{B1} belong to~$H$. Only the joint switch takes the players outside. In particular, among games satisfying the two rank bounds, the preference graph determines whether~$K$ attracts.

Factoring each double-difference matrix shows that the rank assumptions are equivalent to the representations
\begin{equation}\label{factor}
 A_{ij}=e_j+r_i+a_i c_j\,,\qquad B_{ij}=f_i+s_j+d_i b_j\,.
\end{equation}
The terms~$e_j,f_i$ cancel from unilateral comparisons. Every two-row game satisfies these bounds, and both players can have arbitrarily many actions. The bounds concern the two matrices separately and differ from a rank condition on~$A+B$.

\paragraph{Comparison count.}
Suppose~$n\le m$. For each ordered pair of distinct columns~$\ell,j$, choose a row~$i$ maximizing~$A_{i\ell}$ subject to~$(i,j)\notin H$. Skip the pair if no such row exists. Test this row against every~$k$ with~$(k,\ell)\in H$. Replacing a witness by a maximizer preserves the column gain and can only increase the row gain. Closure of~$H$ rules out~$i=k$ in a successful test. Each pair costs~$O(m)$ comparisons. For~$m<n$, interchange the players. Finding the sink components and checking the rank promise are separate tasks, handled by graph search and, for rational inputs, rational elimination.

\subsection{Comparison with pseudoconvexity}

A \emph{cavity} is a two-by-two rectangle with exactly one forbidden cell~$(i,j)$. Let~$(k,\ell)$ be the opposite cell and set
\begin{equation*}
 p=A_{i\ell}-A_{k\ell}\,,\qquad q=B_{kj}-B_{k\ell}\,.
\end{equation*}
The pseudoconvexity condition of~\cite[Definition~3.2 and Theorem~3.6]{BP} requires~$p+q\le0$ in every cavity. For a quantitative bound allowing ties see~\cite[Proposition~3.3]{YuanSunCertificates}. Even if one can rescale the two players' payoffs separately, this sufficient condition can miss an attracting set covered by Theorem~\ref{bim:main}.

\begin{example}\label{ex:ordinal}
Take
\begin{equation*}
 A=\begin{pmatrix}16&-9&26\\-1&-1&-1\\11&1&15\end{pmatrix}\,,\qquad
 B=\begin{pmatrix}1&13&12\\8&-15&-23\\5&-3&-8\end{pmatrix}\,.
\end{equation*}
After we drop the first row and column, the double differences are~$\left(\begin{smallmatrix}25&-10\\15&-6\end{smallmatrix}\right)$ and~$\left(\begin{smallmatrix}-35&-42\\-20&-24\end{smallmatrix}\right)$, both of rank one. Write~$ij$ for cell~$(i,j)$. The strict improvement cycle
\begin{equation*}
 11\to13\to12\to22\to21\to31\to11
\end{equation*}
and the path~$12\to32\to31$ connect seven cells. Neither remaining cell can be reached from these seven, and both can reach~$13$. Thus~$E=\{23,33\}$. The four cavity pairs~$(p,q)$ are
\begin{equation*}
 (-17,11)\,,\qquad(-5,11)\,,\qquad(8,-1)\,,\qquad(10,-1)\,.
\end{equation*}
None satisfies~\eqref{B1}, so~$K$ is a minimal attractor. If~$t>0$ is the ratio of the row and column scaling factors, the inequalities~$tp+q\le0$ would require both~$t\ge11/5$ and~$t\le1/10$.
\end{example}

\section{Backward orbits and local sources}\label{sources}

We first recall two facts about attraction. We include the arguments to specify how they apply on faces and in the presence of ties.

\begin{lemma}[Backward orbits, {\cite[Lemma~2.1]{YuanSunMergers}}]\label{pre:back}
A nonempty compact invariant set~$D$ is attracting if and only if some compact neighborhood~$U$ satisfies
\begin{equation*}
 \{z:\varphi_{-t}z\in U\text{ for every }t\ge0\}=D\,.
\end{equation*}
If~$D$ is attracting and the backward limit set of~$z$ meets~$D$, then~$z\in D$.
\end{lemma}
\begin{proof}
For necessity, apply uniform attraction to~$\varphi_{-t}z$ in a compact attracting neighborhood. A sequence of such times tending to infinity suffices for the last assertion. Conversely, if points arbitrarily close to~$D$ could leave the interior of~$U$, their first exit times would tend to infinity by continuity. A limit of exit points would be on the boundary with its entire past in~$U$, a contradiction. Hence the forward orbits of some neighborhood stay in~$U$. If attraction there were nonuniform, a sequence of endpoints at times tending to infinity would have a limit point outside~$D$ with its entire past in~$U$, again a contradiction.
\end{proof}

For later use, a compact neighborhood~$B$ inside the attracting neighborhood of~$D$ satisfies~$\varphi_t B\subseteq\operatorname{int}B$ for all sufficiently large~$t$. Conversely, given a nonempty compact~$B$ with this property, the maximal invariant subset of~$B$ is nonempty and attracts~$B$ uniformly. Indeed, every limit of~$\varphi_{t_j}z_j$ with~$z_j\in B$ and~$t_j\to\infty$ has its entire orbit in~$B$. This invariant subset lies in the interior of~$B$. All these statements hold in the relative topology of an invariant face. In particular, an attracting set restricts to an attracting set on any face it meets, by intersecting a sufficiently small trapping neighborhood with the face and using Lemma~\ref{pre:back}.

\begin{lemma}[Vertices and faces, {\cite[Lemma~2.2]{YuanSunMergers}}]\label{pre:face}
Every attracting set contains the content of some sink equilibrium. If it contains one vertex of~$H$, it contains~$K$. Thus if~$K$ attracts, it is minimal.
\end{lemma}
\begin{proof}
In the relative interior of a face choose one reference action per player. In the coordinates~$\log(x_i/x_k)$ and~$\log(y_j/y_\ell)$ relative to those actions, the derivative of each coordinate depends only on the other player's coordinates. The divergence vanishes, so the flow preserves volume in these coordinates. A positive-dimensional face therefore has no nonempty compact attracting set contained in its relative interior. A compact trapping neighborhood there would have finite volume and its image at a sufficiently large time would omit a nonempty open part of it. The same argument applies to the reversed flow.

A face of least dimension meeting an attracting set must consequently be a vertex. Membership propagates along every strict improvement edge by Lemma~\ref{pre:back}, since the interior of the edge tends backward to its initial vertex. On a tie edge every point is stationary, so the intersection is both relatively open and closed. Thus the set contains a sink and contains every sink it meets at a vertex.

If all vertices of a face belong to the attracting set, induction on dimension puts the whole boundary in the set. If the restriction to the face were proper, take a proper compact trapping neighborhood there. The complement of its relative interior is nonempty, lies inside the relative interior of the face, and traps for the reversed flow. This contradicts volume preservation. The last assertion follows because an attracting subset of~$K$ must contain a vertex of~$H$.
\end{proof}

A local source always makes~$K$ Lyapunov unstable~\cite[Lemma~2.2]{BP}, \cite[Lemma~1.2]{YuanSunSmall}. To see why, eliminate one used coordinate per player on the witnessing face and extend the polynomial equations to its affine hull. With the remaining used coordinates first, the forward linearization is block upper triangular. The lower diagonal block is diagonal with strictly positive entries, the growth rates of the unused actions. Every generalized eigenspace with nonpositive real part projects to zero in the unused coordinates. Hence the unstable subspace projects onto all those coordinates. By the strong unstable manifold theorem, a curve on the local unstable manifold can be chosen with all unused components of its tangent positive. One side enters the relative interior of the crossing face. Choose a point on this side. It lies outside~$K$ and converges backward to the source, which contradicts stability.

\begin{lemma}[Reduction to four cells]\label{bim:four}
If~$\operatorname{rank}\Delta A\le1$, with no restriction on~$B$, a local source exists if and only if~\eqref{B1} has a witness. Moreover,
\begin{equation*}
 K\cap\overline{\mathcal S\setminus K}\ne\varnothing
 \quad\Longrightarrow\quad \text{\eqref{B1} has a witness.}
\end{equation*}
The same assertions hold with the players interchanged.
\end{lemma}
\begin{proof}
Suppose~\eqref{B1} holds. If both switches are strict, the opposite corner~$(k,\ell)$ is a pure local source. If only the row switch is strict, keep row~$k$ and move a small positive column mass from~$\ell$ to~$j$. Both columns remain tied and row~$i$ still pays more. Both occupied cells belong to~$H$, so this gives a local source. The other case is symmetric. This implication needs no rank bound.

For the converse and the accumulation assertion, fix a crossing rectangle~$I\times J$ and a point~$(x,y)\in K$ with support~$U\times V$ in it. Consider either of the following situations.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The point is a local source on this rectangle.
\item At the point all rows in~$I$ tie and all columns in~$J$ tie. The rectangle also admits a stationary point~$(x^+,y^+)$ of full support.
\end{enumerate}
A sequence of exterior stationary points converging into~$K$ gives (b) by passing to a subsequence with constant support. In either situation unused actions pay at least as much as used ones. Write
\begin{equation*}
 L_i(s)=r_i+a_i s\,,\qquad s_*=\sum_{\ell\in V}c_\ell y_\ell\,.
\end{equation*}
The lines~$L_k$ for~$k\in U$ have the same value at~$s_*$.

\paragraph{A forbidden cell in~$\boldsymbol{U\times J}$.}
Choose a column~$j$ containing such a cell. We claim that for some~$\ell\in V$ a row~$i$ maximizing~$A_{i\ell}$ over~$U$ has~$(i,j)\notin H$. If~$c_j\ne s_*$, choose~$i$ minimizing~$A_{ij}$ over~$U$. Every minimizer is forbidden in column~$j$ by closure. Choose~$c_\ell$ on the other side of~$s_*$ from~$c_j$, allowing equality at~$s_*$. Since the lines meet at~$s_*$, this reverses the weak ordering as required. If~$c_j=s_*$, all of~$U$ ties in column~$j$ and is forbidden there. Choose any~$\ell\in V$ first and then maximize in column~$\ell$.

Since~$(i,\ell)\in H$, we have~$B_{ij}<B_{i\ell}$. But column~$j$ pays at least as much as~$\ell$ against~$x$. Thus some~$k\in U$ has~$B_{kj}>B_{k\ell}$. This gives~\eqref{B1}.

\paragraph{All of~$\boldsymbol{U\times J}$ lies in~$\boldsymbol H$.}
Take any forbidden~$(i,j)\in I\times J$. Then~$i\notin U$ and, for all~$k\in U$,
\begin{equation*}
 L_i(c_j)<L_k(c_j)\,,\qquad L_i(s_*)\ge L_k(s_*)\,.
\end{equation*}
In particular~$c_j\ne s_*$. If the second inequality is strict or the signals~$c_\ell$ vary over~$V$, choose~$\ell\in V$ on the side of~$s_*$ away from~$c_j$, strictly beyond~$s_*$ when needed. Then~$L_i(c_\ell)>L_k(c_\ell)$ simultaneously for all~$k\in U$. Some~$k\in U$ has~$B_{kj}\ge B_{k\ell}$ by the column comparison against~$x$, proving~\eqref{B1}.

It remains that equality holds at~$s_*$ and~$c_\ell=s_*$ throughout~$V$. This can only occur in (b). For any~$\ell\in V$, all rows of~$I$ tie in column~$\ell$, so~$I\times\{\ell\}\subseteq H$. Again~$B_{ij}<B_{i\ell}$. The two columns tie against the full-support mixture~$x^+$, so some~$k\in I$ has~$B_{kj}>B_{k\ell}$. The row tie completes the witness.
\end{proof}

Of the graph properties of~$H$, only closure under weak improvements was used in Lemma~\ref{bim:four}. The same is true of the exclusion of backward orbits below. This distinction matters when we restrict to a subgame, where the part of~$H$ that remains need not be strongly connected.

Case (b) in the proof of Lemma~\ref{bim:four} also gives a converse useful for computation. Interpolate each player's mixture between the two points with a common parameter. All the indifference equalities are linear in the opponent's mixture, so every intermediate profile is stationary and has full support on the crossing rectangle. These exterior stationary points preclude attraction in any rank.

\section{A planar reduction for backward orbits}\label{bim:sec}

We prove the remaining implication of Theorem~\ref{bim:main}. Assume both rank bounds and the absence of local sources. If~$E$ is empty, there is nothing to prove. Otherwise Lemma~\ref{bim:four} and compactness give~$0<\epsilon<1$ such that
\begin{equation*}\tag{B2}\label{B2}
 0<Z(x,y)\le |E|\epsilon\quad\Longrightarrow\quad (x,y)\notin\mathcal S\,.
\end{equation*}
Suppose an orbit outside~$K$ stays in~$\{Z\le\epsilon\}$ for all backward time. Its fixed support~$I\times J$ crosses~$H$. Throughout this section~$t\ge0$ denotes backward time.

The signals~$c\cdot y$ and~$d\cdot x$ in~\eqref{factor} determine all unilateral payoff differences. We first prove that their time averages converge. Even then the integrals of their deviations from the limits could grow sublinearly. We control these deviations separately, using the absence of local sources a second time.

\subsection{Merging actions and bounding tail probabilities}

Within~$I$ merge rows with identical pairs~$(a_i,r_i)$ and within~$J$ merge columns with identical pairs~$(b_j,s_j)$. Ratios of probabilities inside each group are constant. Average~$d_i,f_i$ within a row group and~$c_j,e_j$ within a column group using these fixed conditional probabilities. The group masses then solve exactly the replicator equations for the averaged game. Every group rectangle is either wholly in~$H$ or disjoint from it because all switches within a group are ties. Strict comparisons across the boundary of~$H$ persist under averaging. The value of~$Z$ is unchanged, and stationary points and local sources lift by splitting the probabilities in the original proportions. We keep the notation~$I,J$ for the groups. This reduction is used only in the proof.

Write~$\xi_i=x_i(0)$ and~$\eta_j=y_j(0)$. On any nonempty subrectangle~$I'\times J'$ define
\begin{equation*}
 X_i(p)=\frac{\xi_i e^{a_i p}}{\sum_{k\in I'}\xi_k e^{a_k p}}\,,\qquad
 Y_j(q)=\frac{\eta_j e^{b_j q}}{\sum_{\ell\in J'}\eta_\ell e^{b_\ell q}}\,.
\end{equation*}

\begin{lemma}\label{bim:tail}
Suppose~$I'\times J'$ crosses~$H$ and on it the payoffs take the form
\begin{equation*}
 A_{ij}=e'_j+a_i c'_j\,,\qquad B_{ij}=f'_i+d'_i b_j\,.
\end{equation*}
The planar system
\begin{equation*}\tag{B3}\label{B3}
 \dot p=-\sum_{j\in J'} c'_jY_j(q)\,,\qquad
 \dot q=-\sum_{i\in I'} d'_iX_i(p)
\end{equation*}
has no nonempty compact invariant set on which~$Z(X(p),Y(q))\le\epsilon$.
\end{lemma}
\begin{proof}
If the proposed set contains an equilibrium, its image is an exterior stationary point, contrary to~\eqref{B2}. Otherwise the Poincar\'e--Bendixson theorem gives a periodic orbit in the set. Its interior contains an equilibrium~$(p_0,q_0)$ by the planar index theorem. This equilibrium need not belong to the set.

Fix a forbidden~$(i,j)$ in the subrectangle. If~$c'_j>0$, closure implies that all~$(k,j)$ with~$a_k\le a_i$ are forbidden. On the horizontal ray from~$(p_0,q_0)$ towards decreasing~$p$, the lower tail~$\sum_{a_k\le a_i}X_k(p)$ is nondecreasing along the ray. Indeed, its derivative with respect to~$p$ is the nonpositive covariance of~$a_k$ with its lower-level indicator under~$X(p)$. For~$c'_j<0$ use the upper tail and the opposite ray. For~$c'_j=0$ the whole column in the subrectangle is forbidden. In every case the ray meets the periodic orbit at a point where~$Z$ is at least~$X_i(p_0)Y_j(q_0)$. Each forbidden mass at the equilibrium is thus at most~$\epsilon$, even though different cells may use different intersection points. Summing gives~$0<Z(X(p_0),Y(q_0))\le |E|\epsilon$, contradicting~\eqref{B2}.
\end{proof}

\subsection{Averaged signals and ties}

For~$t\ge1$ put
\begin{equation*}
 u(t)=-\frac1t\int_0^t c\cdot y(w)\,dw\,,\qquad
 v(t)=-\frac1t\int_0^t d\cdot x(w)\,dw\,.
\end{equation*}
Define the backward scores
\begin{equation*}\tag{B4}\label{B4}
 R_i(u)=a_i u-r_i\,,\qquad S_j(v)=b_j v-s_j\,.
\end{equation*}
Integrating the equations for the log ratios gives
\begin{equation*}\tag{B5}\label{B5}
 x_i(t)=\frac{\xi_i e^{tR_i(u)}}{\sum_{k\in I}\xi_k e^{tR_k(u)}}\,,\qquad
 y_j(t)=\frac{\eta_j e^{tS_j(v)}}{\sum_{\ell\in J}\eta_\ell e^{tS_\ell(v)}}\,.
\end{equation*}
Denote the right sides by~$X_{t,i}(u)$ and~$Y_{t,j}(v)$. In time~$\tau=\log t$ the equations are
\begin{equation*}\tag{B6}\label{B6}
 \begin{aligned}
 u'&=F_t(v)-u\,,& F_t(v)&=-c\cdot Y_t(v)\,,\\
 v'&=G_t(u)-v\,,& G_t(u)&=-d\cdot X_t(u)\,.
 \end{aligned}
\end{equation*}

Let~$P$ be the set of~$u$ where the maximum row score is attained at least twice and~$Q$ the analogous set for the column scores. Both are finite since we merged identical affine functions. Define step functions by
\begin{equation*}
 F(v)=-c_j\quad\text{if }j\text{ uniquely maximizes }S_j(v)\,,\qquad
 G(u)=-d_i\quad\text{if }i\text{ uniquely maximizes }R_i(u)\,,
\end{equation*}
taking either adjacent value at a breakpoint. By~\eqref{B5}, the functions~$F_t,G_t$ converge uniformly to~$F,G$ on compact sets avoiding their respective breakpoints. The lines~$u\in P$ and~$v\in Q$ form a grid with nodes~$N=P\times Q$. Let~$L$ be the limit set of the bounded curve~$(u(t),v(t))$.

On a vertical grid line~$u=u_0$ remove the nodes. On each remaining interval, possibly unbounded, the value of~$F$ is constant. Call the interval \emph{tangent} if~$F=u_0$. Put
\begin{equation*}
 I_0=\argmax_{i\in I}R_i(u_0)\,,\qquad
 [g_-,g_+]=\conv\{-d_i:i\in I_0\}\,.
\end{equation*}
On a tangent interval we have the exclusion
\begin{equation*}\tag{B7}\label{B7}
 (u_0,v)\in L\quad\Longrightarrow\quad v\notin[g_-,g_+]\,.
\end{equation*}

Indeed, let~$j$ be the unique maximizing column there. Then~$u_0=-c_j$. Along a sequence approaching~$(u_0,v)$, column~$j$ takes asymptotically all the mass and the row mass concentrates on~$I_0$. The rows of~$I_0$ tie against~$j$, so~$Z\le\epsilon<1$ and closure imply~$I_0\times\{j\}\subseteq H$. If~$v$ belonged to the indicated interval, choose~$x$ supported on~$I_0$ with~$-d\cdot x=v$. Against pure column~$j$, every row outside~$I_0$ in~$I$ pays strictly more. Against~$x$, every other column in~$J$ pays strictly more than~$j$. Perturb~$x$ slightly to have full support on~$I_0$ if necessary. The strict comparisons persist and the row ties are unchanged, yielding a local source. This proves~\eqref{B7}. The horizontal statement follows by symmetry.

\subsection{Convergence of the averaged signals}

\begin{lemma}\label{bim:conv}
The pair~$(u(t),v(t))$ has a limit as~$t\to\infty$.
\end{lemma}
\begin{proof}
Write
\begin{equation*}
 W(u,v)=(F(v)-u,G(u)-v)\,,\qquad W_t(u,v)=(F_t(v)-u,G_t(u)-v)\,.
\end{equation*}
The limiting field~$W$ can jump across a grid line. At a transverse crossing, only the tangential component jumps. On a tangent interval the two possible speeds along the line may differ. We use~\eqref{B7} to give these speeds a common normalization near~$L$. We then slow the motion to a stop at the nodes. The resulting continuous flow will follow the direction of~$W$ at points of~$L$ off the grid.

\paragraph{Constructing the flow.}
Cover~$\R^2\setminus N$ by bounded open balls whose closures avoid~$N$ and meet at most one grid line. On each ball construct a local field~$V_\alpha$ and bounded positive multipliers~$\lambda_{\alpha,t}$ as follows.
\begin{enumerate}[leftmargin=*,label=\textup{(\arabic*)}]
\item Off the tangent intervals use balls avoiding all such intervals and set~$V_\alpha=W$, $\lambda_{\alpha,t}=1$. At a transverse line we use absolutely continuous solutions satisfying the equation almost everywhere.

\item At a point~$(u_0,v)$ on a vertical tangent interval with~$v\notin[g_-,g_+]$, put~$g_0=(g_-+g_+)/2$. Choose a ball so small that~$G(u)-v$ and~$g_0-v$ have the same sign and are bounded away from zero throughout it. This is possible because only rows of~$I_0$ can maximize nearby. Set
\begin{equation*}
 V_\alpha(u,v)=\left((u_0-u)\frac{g_0-v}{G(u)-v},\,g_0-v\right)\,.
\end{equation*}
The first component vanishes on the line. It is Lipschitz across the line since it is Lipschitz on each closed half of the ball with matching traces. For large~$t$ set
\begin{equation*}
 \lambda_{\alpha,t}(u,v)=\frac{g_0-v}{G_t(u)-v}\,.
\end{equation*}
The rows outside~$I_0$ have a uniform score gap on the ball, so their total mass is exponentially small. The denominator therefore has the required sign and a uniform lower bound in absolute value. Use the multiplier one for small~$t$ and interpolate continuously in time once the bound holds. As~$t\to\infty$ and the arguments approach a point on the interval, the first component of~$\lambda_{\alpha,t} W_t$ tends to zero and the second is already normalized.

\item The remaining points of the tangent interval are outside~$L$ by~\eqref{B7}. Around each take a ball whose closure misses~$L$, and set~$V_\alpha=(u_0-u,g_0-v)$ and~$\lambda_{\alpha,t}=1$.
\end{enumerate}
Use the same~$g_0$ all along each vertical tangent interval. Make the symmetric choices on horizontal intervals. For balls centered on a tangent interval require that every point of the ball be less than half as far from its line as from any other grid line. Thus corrections for different lines cannot overlap.

Take a smooth locally finite partition of unity~$\rho_\alpha$ subordinate to the cover. Choose~$C_\alpha\ge1$ bounding~$\|V_\alpha\|$, $\lambda_{\alpha,t}$ and~$\|\lambda_{\alpha,t}W_t\|$ on each ball for all~$t\ge1$. For~$z=(u,v)$ put
\begin{equation*}
 \begin{aligned}
 h(z)&=\frac{\min\{1,\dist(z,N)\}}{1+\sum_\alpha C_\alpha\rho_\alpha(z)}\,,\\
 V&=h\sum_\alpha\rho_\alpha V_\alpha\,,\qquad
 \lambda_t=h\sum_\alpha\rho_\alpha\lambda_{\alpha,t}\,.
 \end{aligned}
\end{equation*}
Use numerator one if~$N$ is empty. Set~$V=\lambda_t=0$ on~$N$. Then~$\|V\|$, $\lambda_t$ and~$\|\lambda_t W_t\|$ are bounded by the numerator.

The field has only finitely many zeros. In an open grid cell affected by a vertical correction, all contributing horizontal components have the sign of~$u_0-u$ wherever the correction is active. The horizontal case is symmetric. Elsewhere within a cell only a zero of~$W$ is possible, at most one per cell. On a vertical tangent interval only~$v=g_0$ can give a zero. The same argument works on horizontal intervals. Transverse intervals contain no zeros and there are finitely many nodes.

Inside the cells and near tangent intervals the field is locally Lipschitz. Near a transverse vertical line away from the nodes the horizontal speed has constant sign and is bounded away from zero. Solutions on the two sides join uniquely at the crossing, with continuous dependence of the crossing time on initial data. The same holds horizontally. At a node the speed is bounded by the distance to the node. Gronwall's inequality gives uniqueness and continuous dependence there in both time directions and precludes reaching the node in finite time from outside. The speed is globally bounded. These properties define a continuous flow~$\Phi_\sigma$ on the plane.

\paragraph{Changing time.}
Write the given solution of~\eqref{B6} as~$z(\tau)$. Starting at~$\tau(0)=0$, use
\begin{equation*}
 \frac{d\tau}{d\sigma}=\lambda_{\exp(\tau)}(z(\tau))+e^{-\tau}\,,\qquad
 \widehat z(\sigma)=z(\tau(\sigma))\,.
\end{equation*}
The right side is positive, continuous and bounded. The last term permits passage through nodes and ensures~$\tau(\sigma)\to\infty$. We claim that~$\widehat z$ is an asymptotic pseudotrajectory of~$\Phi$. For every~$T>0$,
\begin{equation*}\tag{B8}\label{B8}
 \sup_{0\le s\le T}
 \|\widehat z(\sigma+s)-\Phi_s(\widehat z(\sigma))\|\longrightarrow0
 \qquad(\sigma\to\infty)\,.
\end{equation*}

For any sequence~$\sigma_n\to\infty$, bounded position and speed give a subsequence of the translated curves converging uniformly on~$[0,T]$. Its limit lies in~$L$. Away from~$N$ the partition is locally finite and all supports of type~(3) miss this limit curve. At interior points of cells and at tangent intervals, the rescaled velocities converge to~$V$ at the limit point by construction. Here the extra term~$e^{-\tau}W_t$ tends uniformly to zero on bounded sets. Near a transverse vertical crossing the horizontal velocities have common sign and are uniformly bounded away from zero by local uniform convergence of~$F_t$ and positivity of~$h$. Hence these crossing times are isolated on the limit curve, as are horizontal crossings. At nodes the speed bound alone gives convergence to zero.

Consequently the integrands in the translated integral equations converge almost everywhere and are uniformly bounded. Dominated convergence and uniqueness identify the limit with the orbit of~$\Phi$ through its initial point. Continuous dependence and the arbitrariness of the original sequence prove~\eqref{B8}.

\paragraph{Excluding cycles by area.}
Consider the one-form
\begin{equation*}
 \omega=(u-F(v))\,dv-(v-G(u))\,du\,.
\end{equation*}
Its integral along every compact orbit arc in~$L$ is zero. In open cells the field on~$L$ is a positive multiple of~$W$. On a vertical tangent interval~$du=0$ and~$u=F(v)$, with the analogous identities on horizontal intervals. Transverse crossings do not affect the integral. A compact arc without equilibria has only finitely many such crossings by local transversality, uniqueness on tangent intervals and compactness.

On any piecewise~$C^1$ Jordan curve~$\gamma$, both~$F(v)\,dv$ and~$G(u)\,du$ have zero integral. Indeed, the step functions have continuous piecewise linear primitives. On the level set where a coordinate equals a breakpoint its derivative vanishes almost everywhere, so the chain rule suffices. Thus
\begin{equation*}
 \left|\int_\gamma\omega\right|
 =\left|\int_\gamma(u\,dv-v\,du)\right|
 =2\,\operatorname{area}(\operatorname{int}\gamma)\,.
\end{equation*}
This excludes periodic orbits in~$L$.

A cyclic chain of connecting orbits contains a closed subchain without repeated intermediate equilibria, possibly a single homoclinic loop. Uniqueness makes this subchain a Jordan curve. To handle the ends of its arcs, put disjoint disks of radius~$\delta$ around the equilibria. Mark one interior point on each connecting orbit. Keep the arc from its last exit from the initial disk before the mark to its first entry into the terminal disk after the mark. For small~$\delta$ these arcs avoid the other disks, since their only limiting endpoints are the designated equilibria. Join the cut points in each disk by a chord. The resulting piecewise~$C^1$ Jordan curves converge uniformly after reparametrization to the original curve because the omitted tails have vanishing diameters. A fixed closed disk in the original interior stays inside by invariance of winding number. Yet the integral of~$\omega$ comes only from finitely many chords of length at most~$2\delta$ and tends to zero. The area identity gives a contradiction.

By Bena\"im and Hirsch~\cite[Corollary~1.7]{BH}, the limit set of a bounded asymptotic pseudotrajectory of a planar flow with isolated equilibria is a connected union of equilibria, periodic orbits and cyclic orbit chains. Only finitely many equilibria remain possible here, so~$L$ is a singleton. The change of time preserves the limit set.
\end{proof}

\subsection{Bounded fluctuations about the limiting scores}

Let~$(u_*,v_*)$ be the limit from Lemma~\ref{bim:conv} and put
\begin{equation*}
 I_*=\argmax_{i\in I}R_i(u_*)\,,\qquad
 J_*=\argmax_{j\in J}S_j(v_*)\,.
\end{equation*}
By~\eqref{B5}, the probabilities outside these sets are~$O(e^{-\gamma t})$ for some~$\gamma>0$. Along a common subsequence the time averages of~$x,y$ converge to points satisfying
\begin{equation*}\tag{B9}\label{B9}
 \bar x\in\Delta(I_*)\,,\qquad \bar y\in\Delta(J_*)\,,\qquad
 -d\cdot\bar x=v_*\,,\qquad -c\cdot\bar y=u_*\,.
\end{equation*}

Set~$p=t(u(t)-u_*)$ and~$q=t(v(t)-v_*)$. Conditional on~$I_*,J_*$ the strategies in~\eqref{B5} are exactly~$X(p),Y(q)$ from Lemma~\ref{bim:tail} with~$I'=I_*$ and~$J'=J_*$. Write
\begin{equation*}
 f(q)=-\sum_{j\in J_*}(c_j+u_*)Y_j(q)\,,\qquad
 g(p)=-\sum_{i\in I_*}(d_i+v_*)X_i(p)\,.
\end{equation*}
In backward time~$t$ we have
\begin{equation*}\tag{B10}\label{B10}
 \dot p=f(q)+O(e^{-\gamma t})\,,\qquad
 \dot q=g(p)+O(e^{-\gamma t})\,,\qquad p,q=o(t)\,.
\end{equation*}

\paragraph{Nonzero limiting velocities.}
The slopes~$a_i$ on~$I_*$ are distinct, since two maximizing lines with the same slope would have been merged. The same holds for~$b_j$ on~$J_*$. Suppose~$\limsup p=+\infty$ and let~$i_+$ maximize~$a_i$ on~$I_*$. We claim
\begin{equation*}
 g(+\infty)=-(d_{i_+}+v_*)\ne0\,.
\end{equation*}
If it vanished, all columns of~$J_*$ would tie against~$i_+$. Along a sequence with~$p\to+\infty$ we have~$x_{i_+}\to1$ and~$y(J_*)\to1$, where the argument of a probability vector denotes a set of actions. Closure and~$Z\le\epsilon<1$ give~$\{i_+\}\times J_*\subseteq H$.

Some~$j\in J_*$ must satisfy~$-c_j>u_*$, since otherwise~$\dot p$ is bounded above by an integrable function in~\eqref{B10}. Thus arbitrarily close to~$\bar y$ in~\eqref{B9} we can choose~$y'$ of full support on~$J_*$ with~$u'=-c\cdot y'>u_*$. For small enough~$u'-u_*$, row~$i_+$ uniquely maximizes~$R_i(u')$ over~$I$. It has largest slope among the tied rows and there is a strict gap to all other rows at~$u_*$. Pure row~$i_+$ together with~$y'$ now gives a local source on~$I\times J$, a contradiction. The other three directions are symmetric. Thus whenever either coordinate visits an infinite end along a subsequence, the limiting velocity it induces in the other coordinate is nonzero.

\paragraph{Energy bound.}
The derivative of
\begin{equation*}
 \mathcal E(p,q)=\int_0^p g(v)\,dv-\int_0^q f(w)\,dw
\end{equation*}
along~\eqref{B10} is~$O(e^{-\gamma t})$ because the two leading products cancel. Hence the energy has a finite limit. At every infinite end visited by a coordinate, the corresponding primitive grows in absolute value without bound. It follows that along the orbit, whenever one coordinate is sufficiently large in absolute value the other must also be large in absolute value.

Suppose~$|p|$ is unbounded. Choose a sufficiently large level~$R$ first reached at a late time. Throughout the connected excursion with~$|p|\ge R$ beginning at that time, the energy bound keeps~$|q|$ large. Continuity fixes its sign, and we may exclude any bounded end by taking~$R$ larger. Thus~$\dot p$ has constant sign and is bounded away from zero by the preceding paragraph. At first contact it must point outwards. The excursion can never end and~$|p|$ grows at least linearly, contradicting~$p=o(t)$. This proves boundedness of~$p$ and~$q$.

\begin{proof}[Completion of the proof of Theorem~\ref{bim:main}]
Time translation and passage to the limit in~\eqref{B10} give a nonempty compact limit set invariant under~$\dot p=f(q)$, $\dot q=g(p)$. Its image under~$(X,Y)$ still satisfies~$Z\le\epsilon$. Since~$R_i(u_*)$ and~$S_j(v_*)$ are constant on their maximizing sets, on~$I_*\times J_*$ we have
\begin{equation*}
 A_{ij}=e'_j+a_i(c_j+u_*)\,,\qquad
 B_{ij}=f'_i+(d_i+v_*)b_j\,.
\end{equation*}
If the rectangle crosses~$H$, Lemma~\ref{bim:tail} rules out this limit set. If it lies in~$H$, boundedness of~$p,q$ keeps the conditional probabilities on both sets bounded away from zero. Thus~$\bar x,\bar y$ in~\eqref{B9} have full support on~$I_*,J_*$. The maximizing equations give equal payoffs on each support and strictly higher original payoffs for every unused action of~$I,J$. This is a local source on the original crossing rectangle, again impossible. No exterior backward orbit stays in~$\{Z\le\epsilon\}$. Lemmas~\ref{pre:back} and~\ref{pre:face} prove attraction and minimality.
\end{proof}

\section{Two extensions of the criterion}\label{extensions}

\subsection{A rectangular complement and one rank bound}

Suppose~$E=P\times Q\ne\varnothing$ and~$\operatorname{rank}\Delta A\le1$. Here~$P,Q$ denote sets of actions. We use the representation of~$A$ in~\eqref{factor} and place no restriction on~$B$.

\begin{proposition}\label{one:rect}
The absence of~\eqref{B1} is necessary and sufficient for~$K$ to be a minimal attractor under either of the following hypotheses.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every~$b\in Q$, either~$c_b\le\min_{j\notin Q}c_j$ or~$c_b\ge\max_{j\notin Q}c_j$.
\item For every~$i\in P$, either~$a_i\le\min_{k\notin P}a_k$ or~$a_i\ge\max_{k\notin P}a_k$.
\end{enumerate}
If~$P$ contains all rows or~$Q$ all columns, attraction holds without either condition.

More generally, in the absence of~\eqref{B1}, any backward orbit with support~$I\times J$ and~$0<Z\le1/2$ for every~$t\ge0$ must satisfy, for every~$b\in Q\cap J$,
\begin{equation*}
 \liminf_{t\to\infty}w(t)<c_b<\limsup_{t\to\infty}w(t)\,,\qquad
 w(t)=\frac1t\int_0^t c\cdot y(s)\,ds\,.
\end{equation*}
\end{proposition}
\begin{proof}
Necessity follows from Lemma~\ref{bim:four} and the local source obstruction. If~$P$ contains all rows, every column outside~$Q$ strictly outperforms every column in~$Q$ against each row. A uniform payoff gap gives exponential decay of~$y(Q)$ in forward time for~$y(Q)\le1/2$. The case of all columns is symmetric.

Assume there is no witness to~\eqref{B1} and take a backward orbit as in the statement. Write~$L,U$ for the lower and upper limits of~$w$. Fix~$i\in P\cap I$ and put
\begin{equation*}
 D_k(v)=r_i-r_k+(a_i-a_k)v\qquad(k\in I\setminus P)\,.
\end{equation*}
For every~$b\in Q\cap J$ we have~$D_k(c_b)<0$. If~$D_k<0$ on~$[L,U]$, the identity
\begin{equation*}
 \log\frac{x_k(t)}{x_i(t)}=\log\frac{x_k(0)}{x_i(0)}+tD_k(w(t))
\end{equation*}
gives exponential decay of~$x_k$. Call the other rows of~$I\setminus P$ retained. At least one is retained. Otherwise~$x(P)\to1$, so in backward time every column of~$Q\cap J$ eventually has a uniform advantage over every column outside~$Q$. Then~$y(Q)\to1$, contrary to~$Z=x(P)y(Q)\le1/2$.

Suppose that for some~$b\in Q\cap J$ each retained row admits~$v_k\in[L,U]$ with~$v_k>c_b$ and~$D_k(v_k)\ge0$. Each such~$D_k$ has positive slope, so~$c_{b'}<U$ for all~$b'\in Q\cap J$. If~$j\in J$ has~$c_j\ge U$, then~$j\notin Q$ and~$A_{ij}-A_{kj}=D_k(c_j)\ge0$ on every retained row, strictly if~$c_j>U$. Exclusion of~\eqref{B1} yields
\begin{equation*}
 B_{kb}-B_{kj}\le0\,,\qquad\text{strictly if }c_j>U\,.
\end{equation*}
For~$k\in P\cap I$ the inequality is strict by closure. In backward time
\begin{equation*}
 \frac{d}{dt}\log\frac{y_j}{y_b}=\sum_{k\in I}x_k(B_{kb}-B_{kj})\,.
\end{equation*}
The discarded rows have integrable mass. Thus~$y_j\le C_j y_b$ for~$c_j=U$, while columns with~$c_j>U$ decay exponentially. Since~$c_b<U$, the total mass on columns with~$c_j<U$ is at least
\begin{equation*}
 \frac{1-o(1)}{1+\sum_{j\in J:\,c_j=U}C_j}\,.
\end{equation*}
Finiteness now gives~$\limsup c\cdot y(t)<U$, contradicting the definition of~$U$. Replacing~$(a,c)$ by~$(-a,-c)$ rules out the case in which all~$v_k<c_b$.

If~$c_b\le L$ or~$c_b\ge U$, one of these two cases is forced. This gives the strict inequalities in the statement. Under (i), a minimum or maximum signal over~$J$ is attained in~$Q\cap J$, contradicting those inequalities. Under (ii), the slopes of the retained differences~$D_k$ have one sign. A zero slope would force deletion. Hence the choices of~$v_k$ again lie on the same side of~$c_b$. Lemmas~\ref{pre:back} and~\ref{pre:face} finish the proof.
\end{proof}

\subsection{Deleting dominated actions in the negative game}

\begin{corollary}\label{bim:elim}
Allow arbitrary initial ranks. Suppose that on every rectangle crossing~$H$ there exists a possibly empty sequence of deletions in~$(-A,-B)$, each removing an action strictly dominated by a mixture of other current actions. Require that the remaining rectangle lie in~$H$ or that both remaining double-difference ranks be at most one. Then~$K$ attracts if and only if~$H$ has no local source. For rational payoffs both the hypothesis and the criterion admit finite tests.
\end{corollary}
\begin{proof}
Assume there is no local source. On every crossing subrectangle satisfying both rank bounds, apply Lemma~\ref{bim:four} to the restriction of~$H$. This restriction is closed under weak improvements. A local source there is also one in the full game. When the restriction is nonempty, we therefore have the separation~\eqref{B2} on that face. Take a common~$0<\epsilon<1$ for the finitely many such faces.

Suppose an exterior orbit on~$I\times J$ satisfies~$Z\le\epsilon$ for all backward time. Apply a deletion sequence as in the hypothesis and denote the remaining rectangle by~$I'\times J'$. Against the surviving opponent actions each deleted action is strictly dominated in the negative game by a mixture of surviving actions. Indeed, in its original dominating mixture replace each subsequently deleted action in turn by the mixture that dominates it.

First suppose~$I'\times J'\subseteq H$ and take a forbidden~$(k,\ell)\in I\times J$. If only~$k$ was deleted, some surviving row against~$\ell$ has strictly lower original payoff than~$k$. This gives an improvement from~$H$ to~$(k,\ell)$, which is impossible. The case where only~$\ell$ was deleted is symmetric. If both actions were deleted, take a Nash equilibrium of the negative game on the remaining rectangle. Add~$k,\ell$ to its actual supports to form a larger rectangle. Both deleted actions pay strictly more in the original game than the corresponding equilibrium payoffs, so this equilibrium is a local source on the larger rectangle.

Now suppose the remaining rectangle crosses~$H$. The probabilities of deleted actions decay exponentially in backward time. To prove this in deletion order, note that the previously deleted opponent actions have vanishing mass, so the current domination gap is eventually bounded below by a positive constant. If~$\mu$ dominates row~$k$, the derivative of
\begin{equation*}
 \log x_k-\sum_i\mu_i\log x_i
\end{equation*}
is then bounded above by a negative constant. The same argument applies to columns. If the remaining rectangle misses~$H$ entirely, this decay forces~$Z\to1$, a contradiction.

Condition on the surviving actions of each player. The resulting probabilities have log-ratio equations differing from those of the restricted backward flow by~$O(e^{-\gamma t})$ for some~$\gamma>0$. Their forbidden mass is at most~$\epsilon+O(e^{-\gamma t})$. We detail why the proof in Section~\ref{bim:sec} still applies.

Integrating each log-ratio error gives a constant plus an exponentially small remainder. Absorb the constants into positive weights~$\xi_i,\eta_j$ by fixing one reference action per player. Within any group of identical affine scores the conditional proportions converge exponentially to positive limits. Using these limiting proportions in the group averages introduces only exponentially small errors in the log-ratio equations. Thus~\eqref{B5} holds up to relative errors~$O(e^{-\gamma t})$, decreasing~$\gamma$ if needed. Equation~\eqref{B6} acquires a term tending uniformly to zero along the orbit. The exclusion~\eqref{B7} uses only the limiting bound on forbidden mass. The multipliers are bounded after multiplication by~$h$, so the extra term disappears in the translated integral equations proving~\eqref{B8}. In~\eqref{B10} the errors are still exponentially small. The energy argument and the two alternatives for~$I_*\times J_*$ therefore give the same contradiction, since the limiting forbidden mass is at most~$\epsilon$. This proves sufficiency.

For rational data enumerate the crossing rectangles and possible deletion orders. Each step amounts to a linear program maximizing a common domination margin over the current opponent actions. A positive optimum certifies the step. To test for sources enumerate the crossing rectangles and the resident supports in~$H$. Payoff ties, strict payoff comparisons and positivity on the supports are linear constraints on the two mixtures. This is a finite decision procedure without a polynomial complexity claim.
\end{proof}

\section{Two games with the same strict preferences}\label{one:section}

\begin{theorem}\label{one:strict}
There are two rational~$3\times5$ games with double-difference ranks~$(1,2)$ and the same strict preference graph. In each game the unique sink misses just one cell, has no local source and admits no sequence of exterior stationary points converging into its content. In one game~$Z$ decays locally uniformly at an exponential rate. In the other~$K$ is Lyapunov unstable.
\end{theorem}

\subsection{Payoffs and the attracting game}

Label the rows~$R,M,L$ and the columns~$b,-s,+s,-f,+f$, in that order. The slow columns have signal magnitude~$1/10$ and the fast columns have magnitude one. Set
\begin{equation*}
 \theta=\tfrac1{15}\,,\quad \alpha=\tfrac9{10}\,,\quad
 \beta=-\tfrac{6466}{3645}\,,\quad \delta=10^{-6}\,,\quad
 c=(0,-1/10,1/10,-1,1)\,.
\end{equation*}
Take~$A_{Rj}=\theta+\delta-c_j$, $A_{Mj}=0$, $A_{Lj}=\theta+c_j$ and
\begin{equation*}
 B=\begin{pmatrix}
 0&h_s&1&h_f&59/40\\
 0&1&1+\delta&1+\beta/4&1+\beta/4+\delta\\
 0&1&h_s&59/40&h_f
 \end{pmatrix}.
\end{equation*}
Use~$(h_s,h_f)=(-1/10,-1/5)$ for the attracting game and~$(-4,-161/40)$ for the unstable game. All unilateral comparisons are strict and unchanged. The row double differences have rank one. With reference row~$M$ and column~$b$, the minor on rows~$R,L$ and the slow columns of the column double differences is~$(h_s-1)(h_s-1-\delta)\ne0$, giving rank two.

In either positive column the row order is~$R\to M\to L$, and in either negative column it is reversed. On row~$R$, both negative columns improve to~$b$, which improves to either positive column. On row~$L$ the signs interchange. Thus from~$(R,b)$ one can reach~$(L,b)$ through all three cells of either positive column, and return through all three cells of either negative column. The remaining cell~$(M,b)$ is strictly worst for both players in their respective comparisons. Hence
\begin{equation*}
 E=\{(M,b)\}\,,\qquad Z=x_M y_b\,.
\end{equation*}
On either outer row, every column at which the row player gains by switching to~$M$ pays the column player more than~$b$. Thus~\eqref{B1} fails. Lemma~\ref{bim:four} excludes both local sources and accumulation of exterior stationary points.

In the attracting game, for~$Z>0$ and forward time,
\begin{equation*}
 \frac{d}{dt}\log Z
 =\sum_{k,j}x_k y_j\big(A_{Mj}-A_{kj}+B_{kb}-B_{kj}\big)\,.
\end{equation*}
The coefficient at~$(M,b)$ is zero. All the others are at most~$-1/15$. On row~$M$ this follows from the entries of~$B$. On row~$R$ setting~$\delta=0$ gives the upper bounds
\begin{equation*}
 -\tfrac1{15}\,,\quad -\tfrac16+\tfrac1{10}\,,\quad \tfrac1{30}-1\,,\quad
 -\tfrac{16}{15}+\tfrac15\,,\quad \tfrac{14}{15}-\tfrac{59}{40}\,.
\end{equation*}
Row~$L$ interchanges the signs of the column labels. It follows that
\begin{equation*}
 \dot Z\le-\tfrac1{15}Z(1-Z)\,,\qquad
 Z(t)\le Z(0)e^{-t/30}\quad\text{if } Z(0)\le1/2\,.
\end{equation*}
Moving the smaller of~$x_M$ and~$y_b$ to another action puts the point in~$K$ at a distance at most~$\sqrt{2Z}$, proving uniform attraction.

\subsection{A return in ten straight segments}

For the unstable game use backward time again. Starting at an arbitrary real vector~$h=(P,D,N,C)^{\mathsf T}$, solve
\begin{equation*}\tag{O1}\label{O1}
 P'=x_R+x_L\,,\qquad D'=x_R-x_L\,,\qquad N'=x_M\,,\qquad C'=c\cdot y\,.
\end{equation*}
Define linear scores
\begin{equation*}\tag{O2}\label{O2}
 \begin{aligned}
 T_R&=C-(\theta+\delta)(P+N)\,,& T_L&=-C-\theta(P+N)\,,\\
 T_M&=0\,,& S_b&=0\,,\\
 S_{-s}&=\tfrac32P-N+\tfrac52D\,,& S_{+s}&=\tfrac32P-N-\tfrac52D-\delta N\,,\\
 S_{-f}&=S_{-s}+\tfrac14(D-\alpha P-\beta N)\,,&
 S_{+f}&=S_{+s}+\tfrac14(-D-\alpha P-\beta N)\,.
 \end{aligned}
\end{equation*}
Set~$x_i=e^{T_i}/\sum_k e^{T_k}$ and~$y_j=e^{S_j}/\sum_\ell e^{S_\ell}$. Direct differentiation gives~$T_i'=-(Ay)_i$ and~$S_j'=-(x^{\mathsf T}B)_j$. Thus the probabilities follow the backward replicator flow. We need only one such orbit.

Use the section~$S_{-s}-S_{+s}=5D+\delta N=0$ with~$C>0$ and~$P=U>0$. Hold the initial scale~$U$ fixed for one return, put~$\tau=t/U$ and set~$\widehat h(\tau)=h(U\tau)/U$. The normalized initial state is
\begin{equation*}
 (1,-\delta w/5,w,z)^{\mathsf T}\,,\qquad w=N/P\,,\quad z=C/P\,.
\end{equation*}
The velocities still obey~\eqref{O1}, but the scores of the normalized state are multiplied by~$U$ in the exponentials. As~$U\to\infty$, a unique maximizing pair selects a constant velocity. We seek a limiting path with the following successive pairs.
\begin{equation*}\tag{O3}\label{O3}
\begin{array}{c|ccccc}
 k&1&2&3&4&5\\\hline
 (i_k,j_k)&(R,-s)&(R,-f)&(M,-f)&(L,-f)&(L,-s)\\[2pt]\hline
 k&6&7&8&9&10\\\hline
 (i_k,j_k)&(L,+s)&(L,+f)&(M,+f)&(R,+f)&(R,+s)
\end{array}
\end{equation*}
Only one player switches at a time. The successor of segment ten is segment one.

\begin{lemma}\label{one:cert}
For some~$49/100<w_*<51/100$ and~$24/100<z_*<26/100$, the path~\eqref{O3} crosses every switching plane transversely. After division by the new~$P$ the section coordinates return to~$(w_*,z_*)$. The scale increases by a factor greater than two. One multiplier of the normalized return belongs to~$(0,1/100)$ and the other exceeds~$60$.
\end{lemma}
\begin{proof}
Use homogeneous section coordinates~$\xi=(P,N,C)^{\mathsf T}$ and set~$H_0\xi=(P,-\delta N/5,N,C)^{\mathsf T}$. For each segment let~$v_k$ be the velocity in~\eqref{O1} at its pure pair. Let the row vector~$q_k$ be the next score minus the current score of the switching player, read from~\eqref{O2}. The duration row~$\ell_k$, endpoint map~$H_k$ and return matrix~$\mathcal R$ satisfy
\begin{equation*}\tag{O4}\label{O4}
 \ell_k=-\frac{q_kH_{k-1}}{q_k v_k}\,,\qquad
 H_k=H_{k-1}+v_k\ell_k\,,\qquad
 \mathcal R=\operatorname{pr}_{P,N,C}H_{10}\,.
\end{equation*}
For example, the first switch has~$q_1=(-\alpha,1,-\beta,0)/4$ and~$v_1=(1,1,0,-1/10)^{\mathsf T}$, so~$q_1v_1=1/40$. All ten rates~$q_k v_k$ are positive, and~$H_{10}=H_0\mathcal R$. We certify an eigendirection of~$\mathcal R$ on which the prescribed switches occur in order.

Let~$p(t)=\det(t\mathrm{Id}_3-\mathcal R)$ and let~$v(t)$ be the cross product of the first two rows of~$t\mathrm{Id}_3-\mathcal R$, written as a column. With~$a=22500143547/10^{10}$ and~$b=a+10^{-10}$, substitution in~\eqref{O4} gives
\begin{equation*}
 \begin{array}{c|rrrrrr}
 t&0&1/100&a&b&150&250\\\hline
 \operatorname{sgn}p(t)&-&+&+&-&-&+
 \end{array}
\end{equation*}
The three roots are positive and simple, one in each of~$(0,1/100)$, $(a,b)$ and~$(150,250)$. Write~$\lambda$ for the middle root.

Form a list~$\mathcal L$ containing the ten duration rows~$\ell_k$ and the following score comparisons. At each end of each segment subtract every competing score from the active score of the same player, omitting the prescribed tie at that endpoint. Multiply each resulting row on the right by~$H_{k-1}$ at entry or~$H_k$ at exit. There are five strict comparisons per endpoint, hence~$110$ rows in all.

For any row~$d$ put~$f(t)=d v(t)$ and form its Bernstein coefficients on~$[a,b]$,
\begin{equation*}
 \mathcal B(d)=\left(f(a),\,2f\left(\frac{a+b}{2}\right)-\frac{f(a)+f(b)}2,\,f(b)\right).
\end{equation*}
Since~$f$ has degree at most two, its value is the convex combination of these numbers with weights~$(1-s)^2,2s(1-s),s^2$ for~$s=(t-a)/(b-a)$. Writing~$e_1,e_2,e_3$ for the coordinate rows, rational substitution gives
\begin{equation*}\tag{O5}\label{O5}
 \begin{array}{l|c}
 d&\text{range of each entry of }\mathcal B(d)\\\hline
 e_1 &(15,16)\\
 e_2-0.49e_1,\quad 0.51e_1-e_2 &(0,\infty)\\
 e_3-0.24e_1,\quad 0.26e_1-e_3 &(0,\infty)\\
 d\in\mathcal L &(1/25,\infty)
 \end{array}
\end{equation*}
These bounds require only ten applications of~\eqref{O4}, cross products and evaluations at three rational points. The routine \texttt{check\_strict\_return} verifies the bounds and the exact vanishing of all prescribed ties.

It follows that~$\xi_*=v(\lambda)/(e_1v(\lambda))=(1,w_*,z_*)^{\mathsf T}$ is well defined and~$\mathcal R\xi_*=\lambda\xi_*$. Each duration and each strict endpoint gap exceeds~$(1/25)/16=1/400$. The gaps are affine on each segment, and any prescribed tie at one end is strict at the other. This proves strict maximality in each open segment. In particular, throughout the path the largest column score exceeds~$S_b=0$ by at least~$1/400$.

The order of switches persists in a neighborhood, where the normalized return~$F$ is the projective map induced by~$\mathcal R$. In projective coordinates based on its eigenvectors, the multipliers are the other two eigenvalues divided by~$\lambda$. The isolating intervals give the stated bounds.
\end{proof}

\subsection{From the limiting return to an actual orbit}

On a small closed neighborhood of~$(w_*,z_*)$, let~$F_U$ and~$\lambda_U$ be the normalized return and the scale factor of the actual backward trajectory at its first return with the same crossing direction. Write~$\Lambda(w,z)=e_1\mathcal R(1,w,z)^{\mathsf T}$. We show that these returns exist for all sufficiently large~$U$ and that
\begin{equation*}\tag{O6}\label{O6}
 (F_U,\lambda_U)\longrightarrow(F,\Lambda)
 \qquad\text{uniformly on the neighborhood.}
\end{equation*}

First shrink the neighborhood so that a fixed time interval contains all limiting returns and extends a little beyond each, before the next switch. Such a choice is possible by the strict bounds in Lemma~\ref{one:cert} and the linear duration formulas. At the fixed direction the return time is~$(\lambda-1)(1+w_*)$ because~$P'+N'=1$.

Take~$U_k\to\infty$ and a convergent sequence of normalized initial states in this neighborhood. On the chosen interval the normalized curves have uniformly bounded speed and converge uniformly along a subsequence. Pass also to weak-star limits of the probabilities in~$L^\infty$. An action whose score is strictly below the maximum at a point of the limit curve has exponentially small probability uniformly in a neighborhood of that time. Hence the limiting probabilities are supported almost everywhere on maximizing actions. Passing to the integral equations in~\eqref{O1} gives the corresponding differential inclusion.

At each switch in~\eqref{O3} the derivative of the tied score difference depends only on the other player. That player has a unique maximizing action which persists locally. Thus even an arbitrary mixture of tied actions cannot change the nonzero crossing speed. Starting at the initial tie and proceeding through the ten switches gives a unique limit curve up to and slightly beyond the return. It is precisely the piecewise linear path just constructed.

In normalized time the section function~$5D+\delta N$ on this limiting path has slopes
\begin{equation*}
 5,\ 5,\ \delta,\ -5,\ -5,\ -5,\ -5,\ \delta,\ 5,\ 5\,.
\end{equation*}
Its only zeros are the start, the switch from segment five to six and the return. Near these zeros the row maximizer is unique, so the derivatives of the actual section functions converge uniformly there to~$5,-5,5$, respectively. On the intervening compact intervals the limiting section function is bounded away from zero. These facts give a first return with the required direction and convergence of its time. Transversality gives continuity in the initial state and~$U$ for the actual returns. Compactness of the initial neighborhood now proves~\eqref{O6}.

On a smaller neighborhood and for all large~$U$, we have~$\lambda_U>3/2$ and normalized return times bounded away from zero. The maximum normalized column score stays above~$1/800$ throughout each passage by uniform convergence of the paths and the gap to~$S_b$ in Lemma~\ref{one:cert}.

\begin{proof}[Completion of the proof of Theorem~\ref{one:strict}]
Center coordinates~$(u,v)$ at~$(w_*,z_*)$ in an eigenbasis of~$DF$ there, with~$v$ the expanding direction. On a sufficiently small square~$|u|,|v|\le\varepsilon$, the image under~$F$ lies in~$|u|<\varepsilon/2$. The two sides~$v=\pm\varepsilon$ map beyond~$v=\pm2\varepsilon$ on their respective sides, by the multiplier bounds. By~\eqref{O6}, for some~$U_0$ and all~$U\ge U_0$ the image under~$F_U$ lies in~$|u|<\varepsilon$ and the two sides map strictly beyond their respective boundaries.

On the product of the square with~$[U_0,\infty)$ consider the continuous return
\begin{equation*}
 (u,v,U)\longmapsto\big(F_U(u,v),\,U\lambda_U(u,v)\big)\,.
\end{equation*}
Every path joining the two~$v$-faces has an image containing a subpath inside the product that again joins those faces. Take the portion between the first hit of the far face and the last preceding hit of the near face. Start with a crossing segment at fixed~$U\ge U_0$ and repeat this construction in its original parameter interval. We obtain nested nonempty closed subintervals on which the first~$n$ returns all stay in the product. Compactness gives a point for which every return stays there. This uses only uniform convergence of the maps in~\eqref{O6}.

Number the passages from~$n=0$. Passage~$n$ starts at a scale at least~$(3/2)^n U_0$ and takes actual time at least a fixed positive multiple of that scale. The return times cannot accumulate in finite time. Throughout this passage,
\begin{equation*}
 y_b\le\exp\big(-(3/2)^n U_0/800\big)\,.
\end{equation*}
Thus an actual backward orbit from an interior point with~$x_My_b>0$ approaches~$K$. Points arbitrarily close to~$K$ return under the forward flow to that same exterior point. This proves Lyapunov instability.
\end{proof}

\section{Scope and exact checks}\label{checks}

With one rank bound pure comparisons decide the existence of a local source. The second rank bound gives the planar reduction that rules out other obstructions. In Theorem~\ref{one:strict} the expanding return survives even though there is no local source and all unilateral comparisons are strict. The four-cell test therefore leaves the general one-sided decision problem unresolved.

The accompanying file \texttt{anc/exact\_checks.py} uses only the Python standard library. Run
\begin{center}
\verb|python3 anc/exact_checks.py --test|
\end{center}
to check Example~\ref{ex:ordinal}, both games in Section~\ref{one:section} and the rational return certificate. The option \verb|--audit| also compares the four-cell decision with independent support enumeration and rational linear feasibility for all~$4096$ pairs of binary~$2\times3$ matrices and~$200$ pairs of~$3\times3$ matrices of double-difference ranks at most one generated with a fixed seed. The passage to actual orbits in~\eqref{O6} is analytical.

In place of an option one can supply a JSON file with matrices \texttt{A} and \texttt{B} in the same row and column order. Use integers, decimals or quoted fractions. The program reports ranks and tests each sink using zero-based indices. Outside the rank criterion it also checks the rectangular case of Proposition~\ref{one:rect} when applicable and searches for local sources and stationary accumulation on rectangles with at most four rows and four columns. It does not enumerate deletion sequences. The general test returns \texttt{UNKNOWN} for both games of Theorem~\ref{one:strict}. Their opposite conclusions depend on the drift and return arguments above.

\end{document}